\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm,booktabs,xcolor}
\usepackage[margin=2.0cm,top=1.7cm,bottom=1.7cm]{geometry}
\usepackage{url}
\newcommand{\texorpdfstring}[2]{#1}
\newenvironment{points}{\list{$\bullet$}{\setlength{\topsep}{1pt}\setlength{\partopsep}{0pt}\setlength{\itemsep}{0pt}\setlength{\parsep}{0pt}\setlength{\leftmargin}{1.6em}}}{\endlist}
\newtheorem{thm}{Theorem}
\newtheorem{lem}{Lemma}
\newcommand{\1}{\mathbf 1}
\newcommand{\tr}{\operatorname{Tr}}
\newcommand{\ket}[1]{|#1\rangle}
\newcommand{\mean}[1]{\langle #1\rangle}
\newcommand{\norm}[1]{\|#1\|}
\newcommand{\sect}[1]{\par\medskip{\large\bfseries #1}\par\smallskip}
\usepackage{multicol}
\begin{document}
\setlength{\abovedisplayskip}{7pt plus 2pt minus 4pt}\setlength{\belowdisplayskip}{7pt plus 2pt minus 4pt}
\begin{center}
{\Large\bfseries Odd Ones Out}\\[3pt]
{\large Which numbers of locked copies of a qubit are possible}\\[6pt]
David Pietz\qquad{\small Version 1.2, January 4, 2027. Not peer reviewed.}
\end{center}

An unknown qubit cannot be copied. But it can be turned into $n$ copies that are all locked, each with a key of its own, so that any one copy can be opened with the keys, once. This is encrypted cloning, found by Yamaguchi and Kempf \cite{YK}. If all copies and keys are single qubits, it can be perfect for every even $n$ and for no odd $n$ \cite{YK,Gi,HH}. Hui and Huang \cite{HH} ask how large the keys have to be for odd $n\ge3$ if every copy stays a single qubit. I answer this question: no key is large enough, not even for protocols that are only nearly perfect.

\textbf{The rules.} There are $n$ pairs $(S_j,N_j)$, a clone $S_j$ and its key $N_j$. A set of these $2n$ shares \emph{rebuilds} the qubit if the qubit can be recovered from it exactly. It \emph{knows nothing} if its state is the same for every input. What a person holds in classical registers counts as a part of the share. A protocol, that is any encoding channel, is \emph{perfect} if every set that contains at least one complete pair and at least one share of every pair rebuilds the qubit, and every other set knows nothing.

\begin{thm}\label{main}
Let every clone be one qubit. There is a perfect protocol with $n\ge1$ pairs if and only if
\begin{points}
\item $n$ is even and every key has at least two levels, or
\item $n=1$ and the key has at least four levels.
\end{points}
\end{thm}
\begin{center}\small
\begin{tabular}{l@{\quad}cccccccc}\toprule
locked copies, one qubit each & 1&2&3&4&5&6&7&8\\\midrule
levels that a key needs & 4 & 2 & never & 2 & never & 2 & never & 2\\\bottomrule
\end{tabular}
\end{center}
The keys may have any finite size, parts of the system may be thrown away, and nothing is assumed about the kind of code. Nearly perfect protocols do not exist either:
\begin{thm}\label{leak}
For every odd $n\ge3$ there is an $\varepsilon>0$ with the following property. In every protocol with $n$ pairs whose clones are single qubits, however large the keys are, some set that should rebuild the qubit does so with an entanglement fidelity below $1-\varepsilon$, or some set that should know nothing has more than $\varepsilon$ bits of mutual information with a qubit $A$ that is maximally entangled with the input.
\end{thm}
But one larger clone, with a larger key, is enough:
\begin{thm}\label{door}
For every odd $n\ge3$ there is a perfect protocol in which one clone and its key have four levels and all other shares are single qubits.
\end{thm}
\begin{proof}
Take the protocol of \cite{YK} with $n+1$ pairs of qubits, which is perfect \cite{YK,Gi}, and give two of its pairs to the same hands. The two clones are the large clone, the two keys its key. A set of shares has a complete pair, or a share of every pair, before the gluing if and only if it does so afterwards.
\end{proof}

\sect{1. Labels}
Let $A$ be a qubit that is maximally entangled with the input. Keep everything that is thrown away in a system $D$. Then $A$, the $2n$ shares and $D$ are in a pure state $\psi$. A set $X$ knows nothing if and only if $\rho_{AX}=\rho_A\otimes\rho_X$, and it rebuilds the qubit if and only if all the rest, with $D$, knows nothing. $\mean{\,\cdot\,}$ is the mean value in $\psi$. Number the places: $0$ is $A$, and $j$ is the clone $S_j$. A letter is one of $x,y,z$, $\sigma_c^{(q)}$ is the Pauli matrix with letter $c$ at the place $q$, and for a string $P$ of letters on some places $\sigma_P$ is the product of its Pauli matrices.

\begin{lem}\label{alone}
Let $R$ be a set of shares that knows nothing, and let $R\cup\{S_j\}$ rebuild the qubit. Then $\rho_{S_jR}=\frac12\1\otimes\rho_R$.
\end{lem}
\begin{proof}
Let $E$ be all the rest except $A$. In bits, $1+S(R)=S(AR)=S(S_jE)\le S(S_j)+S(E)$ and $1+S(E)=S(AE)=S(S_jR)\le S(S_j)+S(R)$. Together $S(S_j)\ge1$. So $S(S_j)=1$, and both are equalities.
\end{proof}

Let $T$ be a set that rebuilds the qubit, with the clones $S_j$, $j\in C$, and the keys $N_j$, $j\in F$. Call it \emph{tight} if it knows nothing without any one of its clones. By Lemma~\ref{alone} then $\rho_T=2^{-|C|}\1\otimes\rho_F$, where $\rho_F$ is the state of the keys in $T$.

\begin{lem}\label{labels}
Let $T$ be tight. There are Hermitian operators $Z_P$ on its keys, the \emph{labels}, one for each string $P$ of letters on all the places $\{0\}\cup C$, with the following property. Put $\Gamma^{q,c}=\sum_{P_q=c}\sigma_{P\setminus q}\otimes Z_P$, where $P\setminus q$ is $P$ without its letter at $q$. Then
\begin{equation}\label{mirror}
\Gamma^{q,c}\,\psi=\sigma_c^{(q)}\psi\qquad\text{for every place $q\in\{0\}\cup C$ and every letter $c$,}
\end{equation}
and $\sum_P\norm{Z_P\psi}^2=3$. So $\Gamma=\sum_P\sigma_P\otimes Z_P$ satisfies $\Gamma\psi=3\psi$.
\end{lem}
\begin{proof}
Since $T$ rebuilds the qubit, there are Hermitian $G_a$ on $T$ with $G_a\psi=\sigma_a^{(0)}\psi$. Write $G_a=\sum_UU\otimes K_U$, where $U$ runs through the products of Pauli matrices and identities on the clones and the $K_U$ are Hermitian operators on the keys. The Pauli matrices are only a basis here, nothing is assumed about the code. By the form of $\rho_T$ the vectors $(U\otimes K_U)\psi$ are orthogonal to each other. If $U$ has an identity at a clone $S_q$, then $T$ without $S_q$ knows nothing, so $\norm{(U\otimes K_U)\psi}^2=\mean{(U\otimes K_U)\,\sigma_a^{(0)}}=0$, and this term can be left out. The $K_U$ that remain are the labels, and (\ref{mirror}) holds for $q=0$. In particular $\sum_{P_0=a}\norm{Z_P\psi}^2=1$ for each $a$.

Let $q\in C$ and $w_c=\sum_{P_q=c}\norm{Z_P\psi}^2$. A product of Pauli matrices on the places $\{0\}\cup C$ that has an identity somewhere, but not everywhere, times any operator on the keys has the mean value $0$: if it acts on $A$, because $T$ is tight, and if not, by the form of $\rho_T$. Therefore $\norm{\Gamma^{q,c}\psi}^2=w_c$. And by (\ref{mirror}) for $q=0$ we get $\mean{\sigma_P\otimes Z_P}=\norm{Z_P\psi}^2$, so $\mean{\sigma_c^{(q)}\Gamma^{q,c}}=w_c$. Hence $\norm{\sigma_c^{(q)}\psi-\Gamma^{q,c}\psi}^2=1-w_c\ge0$. But $w_x+w_y+w_z=3$. So each $w_c$ is $1$, and the three squared differences vanish.
\end{proof}

\sect{2. Counting}
Let $T$ and $T'$ be tight, with labels $Z_P$ and $Z'_Q$. Then
\begin{equation}\label{nine}
9=\langle\Gamma\psi,\Gamma'\psi\rangle=\sum_{P,Q}f(P,Q),\qquad f(P,Q)=\mean{\sigma_P\sigma_Q\otimes Z_PZ'_Q}.
\end{equation}
If $q$ is a place of both, then by (\ref{mirror}) the terms with equal letters at $q$ add up to
\begin{equation}\label{three}
\sum_{P_q=Q_q}f(P,Q)=\sum_c\langle\Gamma^{q,c}\psi,\Gamma'^{\,q,c}\psi\rangle=3 .
\end{equation}
Let $d(P,Q)$ be the number of common places with different letters. Then $\sigma_Q\sigma_P=(-1)^{d(P,Q)}\sigma_P\sigma_Q$. So if $Z_P$ and $Z'_Q$ commute, then
\begin{equation}\label{real}
\overline{f(P,Q)}=\mean{\sigma_Q\sigma_P\otimes Z'_QZ_P}=(-1)^{d(P,Q)}f(P,Q):
\end{equation}
$f(P,Q)$ is real if $d(P,Q)$ is even, and imaginary if it is odd. Let $W(P,Q)$ be the set of all places at which $\sigma_P\sigma_Q$ is not the identity.

\begin{lem}\label{silent}
Let $W$ be the set of places at which a product of Pauli matrices is not the identity, and let $X$ act on the keys $N_j$, $j\in J$. The product times $X$ has the mean value $0$ if
\begin{points}
\item[(i)] $0\in W$, and the clones in $W$ with these keys do not rebuild the qubit, or
\item[(ii)] $0\notin W$, and there is a clone $j\in W$ with $j\notin J$ (for $n\ge2$), or
\item[(iii)] $W=\{j\}$ is a single clone.
\end{points}
\end{lem}
\begin{proof}
(i) Such a set knows nothing. (ii) and (iii) follow from Lemma~\ref{alone}, where $R$ consists of all shares of the other pairs, or of all keys.
\end{proof}

\sect{3. No protocol for odd \texorpdfstring{$n\ge3$}{n>=3}}
Suppose that there is one. For $l\ne i$ I use the sets
\[T_l=\{S_1,\dots,S_n,N_l\},\qquad T_{il}=\{S_i,S_l\}\cup\{N_j:\,j\ne l\}.\]
They rebuild the qubit. Without one of its clones each of them misses a pair or has no complete pair, so they are tight.

\textbf{Step 1. For odd $n$ all keys carry the same labels.} Let $l\ne i$ and take $T=T_l$, $T'=T_i$, with the labels $Z^l_P$ and $Z^i_P$. They commute, because they act on different keys. Every place belongs to both sets, so $d=|W|$. By Lemma~\ref{silent} only five sets $W$ can occur in (\ref{nine}): none, $\{l,i\}$, all places, all but $l$, all but $i$. In two of these cases the letters at $l$ are equal: none, and all but $l$. By (\ref{three}) at the place $l$ these terms add up to $3$. But ``all but $l$'' has $n$ places, and $n$ is odd. So by (\ref{real}) its terms are imaginary, and the terms with $P=Q$ have the real part $3$:
\[\operatorname{Re}\sum_P\langle Z^l_P\psi,Z^i_P\psi\rangle=3=\sum_P\norm{Z^l_P\psi}^2=\sum_P\norm{Z^i_P\psi}^2 .\]
Hence $Z^l_P\psi=Z^i_P\psi$ for every string $P$.

\textbf{Step 2. Such labels are impossible.} Take $T=T_i$ and $T'=T_{il}$, with the labels $Z^i_P$ and $Z'_Q$. All keys here are keys $N_j$ with $j\ne l$. The common places are $0$, $i$ and $l$. By Lemma~\ref{silent}~(i) and (ii) a term can only be different from $0$ if $W$ contains both $0$ and $l$, or neither of them. Then $d(P,Q)$ is even if the letters at $i$ are equal, and odd if they are different.

In $f(P,Q)=\langle Z^i_P\psi,\,\sigma_P\sigma_Q\otimes Z'_Q\,\psi\rangle$ we may replace $Z^i_P$ by $Z^l_P$, by Step~1. The key $N_l$ is not in $T_{il}$, so $Z^l_P$ commutes with $Z'_Q$, and (\ref{real}) holds here as well. So the terms with different letters at $i$ are imaginary. The terms with equal letters at $i$ add up to $3$ by (\ref{three}). Together that is $9$ by (\ref{nine}). So $9$ has the real part $3$. This is a contradiction. \qed

For even $n$ the sets ``all but one'' have an even number of places, their terms are real, and Step~1 says nothing. In the protocol of \cite{YK} the terms with $P=Q$ add up to $0$.

\sect{4. No nearly perfect protocol either}
Suppose that Theorem~\ref{leak} is wrong for an odd $n\ge3$. Then there are protocols whose errors tend to $0$, with keys that may become larger and larger. Take the sets $T$ of Section~3 in each of them. Let $\mathcal D_T$ be the channel that rebuilds the qubit from $T$, and $G_a=\mathcal D_T^\dagger(\sigma_a^{\mathsf T})$. These are Hermitian operators on $T$ with norm at most $1$, and $\norm{G_a\psi-\sigma_a^{(0)}\psi}^2\le2-2\mean{G_a\sigma_a^{(0)}}\to0$. Write $G_a=\sum_UU\otimes K_U$ as in the proof of Lemma~\ref{labels}. The norm of $K_U=2^{-|C|}\tr_C(UG_a)$ is at most $1$, too.

Sections 1 to 3 use only mean values of products of these operators and of Pauli matrices. For every $T$ these are finitely many operators. So there are countably many such products, each has a mean value of modulus at most $1$, and there is a subsequence along which all of them converge. The limits are the mean values in a vector $\psi$ of a Hilbert space on which such operators act (this is the GNS construction). There operators on different shares still commute, and $G_a\psi=\sigma_a^{(0)}\psi$.

It remains to see that in the limit the same mean values vanish as before. Let $X$ be a set that should know nothing. Then $I(A:X)\to0$, and by Pinsker's inequality $\rho_{AX}$ comes close to $\frac12\1\otimes\rho_X$. Let $R$ and $S_j$ be as in Lemma~\ref{alone}. Then $I(A:RS_j)\to2$, because the state that is rebuilt from $RS_j$ comes close to a maximally entangled one and processing cannot increase the mutual information. Also $I(A:R)\to0$, and
\[I(A:RS_j)-I(A:R)=S(S_j|R)-S(S_j|AR)\le S(S_j|R)+1 .\]
So the relative entropy $D(\rho_{S_jR}\,\|\,\frac12\1\otimes\rho_R)=1-S(S_j|R)$ tends to $0$, and by Pinsker's inequality $\rho_{S_jR}$ comes close to $\frac12\1\otimes\rho_R$. Do this for one clone of a tight set $T$ after the other, and $\rho_T$ comes close to $2^{-|C|}\1\otimes\rho_F$. The size of the keys appears in none of these bounds. So the lemmas and both steps hold in the limit, and they lead to the same contradiction. \qed

\sect{5. One copy, and three boxes}
Let $n=1$. By Lemma~\ref{alone} and its proof $A$ and $S_1$ are maximally mixed together, and each of them is uncorrelated with $D$. Turning round both spins, $\sigma\to-\sigma$ on $A$ and on $S_1$, does not change $\rho_{AS_1D}$, because every term acts on both of them or on neither. So this state has a positive partial transpose for the cut between $AS_1$ and $D$, and the reduction criterion \cite{HH99} gives $\rho_{AS_1D}\le\frac14\1$. The state of $N_1$ has the same nonzero eigenvalues. So none of them is larger than $\frac14$, and the key uses at least four levels and has an entropy of at least two bits. (If $N_1$ and $D$ are completely random, this is \cite[Theorem~8~(i)]{WI}.) Four levels are enough: that is the quantum one-time pad \cite{AMTW}, $\varphi\mapsto\frac12\sum_{\mu=0}^3\sigma_\mu\varphi\otimes\ket\mu\otimes\ket\mu$ with $\sigma_0=\1$, and the last system is thrown away. For even $n$ the protocol is from \cite{YK}; that all other sets know nothing is \cite[Proposition~2]{Gi}. A key with one level could make no difference, so every key has at least two. This completes the proof of Theorem~\ref{main}. \qed

What is thrown away can also be given to a third person. \emph{One qubit can be shared among three parties with $b\le c\le d$ levels, so that any two of them can rebuild it and no single one knows anything, if and only if $b\ge3$, or $b=2$ and $c\ge4$.} For $b=2$ throw away the largest share. What is left is one clone with its key, so $c\ge4$, and the one-time pad above, with nothing thrown away, has the sizes $2,4,4$. For $b\ge3$ use the scheme of Cleve, Gottesman and Lo \cite{CGL} for $3,3,3$. With $b=1$ one party would have to rebuild the qubit alone. The sizes $2,2,2$ and $2,3,3$ belong to two of the eight exceptions in \cite{WI}: there is no absolutely maximally entangled state on $2\times2\times2\times2$ and on $2\times2\times3\times3$. In this picture they are locks whose key has too few levels.

\sect{6. Remarks}
\textbf{What was known.} Encrypted cloning and its protocol for qubits are from \cite{YK}. Gianini et al.\ \cite{Gi} proved that it keeps every secret for even $n$ and found that it leaks for odd $n$. Hui and Huang \cite{HH} proved that no protocol is perfect for odd $n$ if all clones and one of the keys are single qubits, by turning round all spins (their Appendix~A; the argument in Section~5 is a relative of it), and that three levels for every share are enough for all $n$. At the same time Calvi et al.\ \cite{Ca} found perfect protocols with any odd number of levels for $n\ge2$, and excluded odd $n$ for qubits within one family of encoders. Bai, Zhou and Luo \cite{Bai} close the leak by giving every participant a piece of a classical secret as well, so their clones are larger than one qubit; by Theorem~\ref{main} pieces for the keys alone cannot do it. Encrypted cloning was related to secret sharing in \cite{YK}, see also \cite{Gi2}; its link to absolutely maximally entangled states is in \cite{LL}, and that of secret sharing in \cite{He}. The general theory, with lower bounds for the size of a share, is Gottesman's \cite{Go}. If the key of a one-time pad is classical, it needs two bits \cite{AMTW}, and \cite{Sun} has the smallest sizes for several schemes with classical and quantum shares. Sorting Pauli strings and counting their signs goes back to Shor and Laflamme \cite{SL} and to Rains \cite{Ra}; the nearest relative is the parity rule of \cite{HGS}. Here the strings carry operators on the keys, and two sets of shares are compared.

\textbf{Open.} Can one clone with three levels replace the one with four in Theorem~\ref{door}? And how large is the smallest leak in Theorem~\ref{leak}? The proof gives no number. For shares that are single qubits, the smallest leak as a function of $n$ and of the allowed error is the second open problem of Hui and Huang \cite{HH}.

\textbf{How it was made.} I am not a mathematician or a physicist. I asked the questions. The mathematics, the programs and this text were worked out by AI systems, two instances of Claude (Anthropic) and ChatGPT (OpenAI), which checked one another's work. The proof assistant Lean has checked all of Theorem~\ref{main}, from the definition of a perfect protocol on. The Lean files and the programs are at \url{https://github.com/Siigari/odd-ones-out}. Comments are welcome: \texttt{math@davidpietz.com}.

\renewcommand{\section}[2]{}
{\small\textbf{References}}\vspace{2pt}
\setlength{\multicolsep}{0pt}
\begin{multicols}{2}
\footnotesize\raggedright

\end{multicols}
\end{document}